\documentclass[11pt,a4paper]{article}
\usepackage[margin=26mm,top=24mm,bottom=25mm,headheight=15pt,headsep=9mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage{color}
\definecolor{refink}{rgb}{0.02,0.27,0.39}
\usepackage[colorlinks=true,linkcolor=refink,citecolor=refink,urlcolor=refink]{hyperref}
\hypersetup{pdftitle={The price of one bit in unbiased sum-quota sampling},
pdfauthor={Xianran Ba},
pdfsubject={Design-based estimation with a deterministic message budget},
pdfkeywords={sum-quota sampling, design unbiasedness, finite populations, communication constraints, vector quantization}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\newcommand{\Var}{\operatorname{Var}}
\newcommand{\E}{\mathbb E}
\newcommand{\ind}{\mathbf 1}
\newcommand{\ActivePops}{\mathcal I}
\newcommand{\rel}{\widetilde S}

\newcommand{\eps}{\varepsilon}

\newcommand{\doi}[1]{\href{https://doi.org/#1}{doi\,#1}}
\begin{document}
\thispagestyle{plain}
\noindent{\small\scshape Finite-population inference \hfill Research draft v2.2 \quad 25 December 2026}
\par\noindent\rule{\linewidth}{.5pt}
\begin{center}
{\LARGE\bfseries The price of one bit in unbiased\\[3pt]sum-quota sampling\par}
\vspace{4pt}
\setlength{\parskip}{0pt}
{\large Xianran Ba\par}
{\small Zhejiang University of Technology, Hangzhou, China\par}
{\footnotesize\href{https://orcid.org/0009-0003-0673-9519}{https://orcid.org/0009-0003-0673-9519}\par}
\end{center}

\begin{abstract}
A recipient observes the sampled types without their labels.
How much does one extra bit about the labels reduce the variance of
two design-unbiased estimates? For a family of heterogeneous sum-quota
designs, we optimize deterministic reports under fixed-length messages.
With equal weights, reducing the budget from two bits to one raises
optimal risk by a fraction approaching $2/13$ from above, while the
absolute increase averaged over active populations tends to zero.
Under a vanishing weight perturbation, exact optimality requires $2r+1$
symbols for $r+2$ units, yet three symbols give relative excess risk
of order $r^{-2}$. Unbiasedness couples the two outputs on complete
samples. For five and six symbols we derive sharp weight-ratio
thresholds for when this coupling can change the optimum.
\par\smallskip\noindent\textit{Keywords.} Sum-quota sampling, design unbiasedness,
finite populations, communication constraints, vector quantization.
\end{abstract}

\section{A question about the sampled labels}\label{sec:intro}
Consider an audit with outcome-dependent costs. For each of two
designated units, we want the probability that the audit includes that
unit and that every sampled unit is a hit. The recipient knows the
multiset of outcomes and costs. If all observations are hits and one
unit is missing, either designated unit could be absent, or both could
be present. A single bit cannot distinguish all three possibilities.

We require unbiasedness under the sampling design for every fixed
population. This leaves room to reduce an estimate on a partial sample
and compensate on a complete one. A single message must carry both
estimates. We choose a family in which the sample omits at most one
unit. This lets us eliminate all unbiasedness equations before choosing
the message.

The first question is how much the second bit is worth. We solve it
uniformly over population sizes and bounded weight ratios
(Theorem~\ref{thm:sharp}). The second is how many symbols are needed
for exact or approximate optimality under nearly equal weights
(Theorem~\ref{thm:separate} and Proposition~\ref{thm:curve}).
The third is when two separate scalar optimizations suffice.
Theorems~\ref{thm:grid} and~\ref{thm:threshold} answer this by tracking
the number of pairs of scalar outputs that must be recoverable.

\paragraph{A four-unit example.}
Let the two designated units cost 3 each and the other two cost 3 and 4.
All four are hits. Stop just after the cumulative cost exceeds 9, or
when the sample is complete. If the last unit costs 3, the recipient
sees $\{3,3,4\}$ in all three cases. The literal reports are
$(0,1),(1,0),(1,1)$. If the last unit costs 4, the recipient sees the
complete sample. Each case has probability $1/4$.

With one bit the first two reports must both become $(0,0)$ in any
table valid across the family (Proposition~\ref{prop:count}). The third
stays $(1,1)$. To keep both means at $3/4$, the complete sample must
now report $(2,2)$. The variance of each coordinate rises from $3/16$
for the literal report to $11/16$. Theorem~\ref{thm:sharp} compares
the best tables over the entire family, allowing optimization on both
sides of the comparison.

\clearpage
\subsection*{Two comparisons with different denominators}
Write $S_K$ for the minimum weighted sum of the two design variances,
scaled by population size, when each anonymous record admits at most
$K$ output pairs. Write $\rel_K$ for the minimum when the two scalar
lists still have to fit the partial record, but the number of pairs on
the complete record is unrestricted. The parameter $\kappa$ bounds the
largest evaluation weight divided by the smallest on populations with
a nonconstant event indicator.

\begin{center}
\small
\begin{tabular}{@{}p{.28\linewidth}p{.205\linewidth}p{.425\linewidth}@{}}
\toprule
Question & Relative loss & Result in this design\\
\midrule
Two bits reduced to one
& $(S_2-S_4)/S_4$
& At equal weights the loss is strictly above $2/13$ and tends to that limit (about $15.38\%$). The absolute increase averaged over active
populations tends to zero.\\[5pt]
Ignoring pairs at fixed~$K$
& $(S_K-\rel_K)/\rel_K$
& At $K=5$ the eight-unit example gives $0.01034\%$.
The full and relaxed calculations use the same nominal budget.\\
\bottomrule
\end{tabular}
\end{center}
A pair constraint can first matter at five symbols. For five and six,
respectively, the largest weight ratios guaranteeing equality at every
size are about $2.27124$ and $2.19621$. Above the corresponding threshold,
some designs have a strict gap at all sufficiently large sizes. With seven
or more symbols, any ratio bound above one allows a gap once $r>K$. At $r\le K$ the pair
count is automatically within budget. Using five or six symbols costs
three bits in either case.

The boundary at five has a simple explanation. When both
scalar lists contain zero, they share a single output $(0,0)$. In a
complete sample the compensating values for the two coordinates occur
together. Two lists with two and three entries can therefore fit in five
symbols on a partial sample, yet require six on a complete one.

\subsection*{Relation to earlier work}
\textit{Sampling and estimation.}
Pathak~\cite{pathak} studied unbiased estimation under a fixed cost.
Kremers~\cite[Theorems 2.1--2.2]{kremers} treated completeness and
minimum variance in a sum-quota model with unobserved labels. Our type
supports vary by label. The observer knows the labels, the recipient
knows only the multiset before the message arrives, and the population
can be exhausted before the quota is met. We derive the feasible reports
under these assumptions. Cohen and Kaplan~\cite{cohen} also exploit
partial information for unbiased estimation. Our additional restriction
limits the number of reports available at each multiset.

\textit{Coding and quantization.}
The alphabet of a fixed table follows from the elementary shared-information
case of zero-error coding~\cite{witsenhausen}. Function coding with decoder
side information has a broader history~\cite{orlitsky}. Here the table is
itself an optimization variable. Unbiased quantization in the sense of
P\"otzelberger~\cite[Definition 1]{potzelberger} constrains the support of
a distribution under a convex order. Our equalities concern expectations
under each sampling law, and the alphabet can be reused across multisets.

\textit{Least squares.}
We use the classical efficiency bound in Section~\ref{sec:curve},
standard scalar quantization and interval clustering~\cite{song,wang,wu},
and the merge identity of Ward~\cite{ward}. Equality constraints on
observations also arise in constrained clustering~\cite{ravi}.
The inverse-square behavior of scalar quantizers is classical~\cite{gray}.
Here the finite risk constants and the conditions for retaining a common
message depend on the sampling equations.

\clearpage
\section{The sampling design and its two relevant records}\label{sec:model}
There are $M=r+2$ units, $r\ge2$. Two designated units carry labels
$0,1$. The others have labels $o_1,\ldots,o_r$. We use $j$ for the index
of ordinary unit $o_j$. A type is a signed integer. Its absolute value is the
cost and its sign indicates a hit $(+)$ or a miss $(-)$. A population $P$
assigns one admissible type to each label.
\[
\begin{array}{c|cc}
  &\text{hit types}&\text{miss types}\\\hline
0 &3&-1,-2\\
1 &2,3&-2,-3\\
\text{each ordinary label}&2,3,4&-3,-4
\end{array}
\]
There are $12\cdot5^r$ populations. For fixed $P$, sample in a uniformly
random order without replacement. Retain the first item that makes the
cumulative cost \emph{strictly greater} than $\tau=4r+1$ and stop there.
If this never happens, retain the entire population.

The encoder observes the unordered labeled record $L$. Both parties
know its multiset of signed types $T(L)$. Write $f_i(L)$ for the indicator
that all sampled units are hits and designated unit $i$ is sampled.
The target is $(\E_P f_0,\E_P f_1)$. A table $v$ assigns each reachable
record a vector in $[0,2]^2$ with
\begin{equation}\label{eq:unb}
 \E_P v_i=\E_P f_i\qquad (i=0,1,\ \text{every }P).
\end{equation}
The allowance above one permits compensation. It applies to individual
reports, while their expectations are probabilities.

The parties agree on the table in advance. For deterministic exact recovery the smallest alphabet for this table is
\begin{equation}\label{eq:alphabet}
 K(v)=\max_T\bigl|\{v(L):T(L)=T\}\bigr|.
\end{equation}
Distinct vectors for one $T$ need distinct symbols, and numbering them
separately within each $T$ suffices. The worst-case fixed length is
$\lceil\log_2 K(v)\rceil$ bits. All constraints below use \emph{at most}
the given alphabet size.

\subsection{Eliminating the unbiasedness equations}
Any $r$ costs sum to at most $4r$. A proper record therefore omits exactly
one unit. Put $e(P)=|\{i:\sum_{j\ne i}|P_j|\le\tau\}|$, where the indices
here run over all units. Each attainable proper record has probability
$1/M$, according to which unit came last. The full record $F_P$ has
probability $e(P)/M$.

\begin{lemma}\label{lem:free}
All admissible tables are parametrized by independent numbers
$x_j,y_j,z\in[0,1]$. In the proper all-hit record
$D=(3,3,4^{r-1})$, the outputs are
\[
 (1,1),\qquad (s_j,0)=(1-x_j,0),\qquad (0,t_j)=(0,1-y_j).
\]
These cases omit an ordinary label, unit 1, or unit 0, respectively.
In the last two cases $j$ is the ordinary label of type 3. In
$H=(2,4^r)$ the output is $(0,1-z)$. All remaining proper records report
$f$. Whenever $e(P)>0$ the full output is
\begin{equation}\label{eq:comp}
 v(F_P)=f(F_P)+\frac1{e(P)}
 \sum_{L\text{ proper, attainable under }P}\bigl(f(L)-v(L)\bigr).
\end{equation}
Powers in a multiset indicate multiplicity.
\end{lemma}

\newpage
\begin{proof}
Complete a proper record containing a miss by another miss. At least one
miss is then always observed. Nonnegativity and \eqref{eq:unb} force zero
on the given record. Complete an all-hit proper record by a miss. Only
that proper record can earn a reward, so $0\le v_i(L)\le f_i(L)$.
Equation~\eqref{eq:unb} gives \eqref{eq:comp}. If some completion has
$e=0$, all its attainable reductions vanish by nonnegativity.

A proper all-hit record has deficit at most two from $r+1$ copies of 4
and includes a designated label. The possibilities are $D,H$ and
$E=(3,4^r)$. For an omitted ordinary label, completing with cost 4 gives
$e=0$. In $E$, either missing designated label can have cost 3, again
giving $e=0$. Thus $E$ has the two fixed outputs $(1,0),(0,1)$.
In $H$ the missing unit is 0. In $D$ the only free records omit a
designated unit.

For a proper record of cost $\tau+d$ completed with cost $c$, a retained
unit contributes to $e$ precisely when its cost is at least $d+c$.
The following counts use the displayed order of completing types.
\[
\begin{array}{c|c|cc|cc}
 &\text{missing unit}&\text{hit}&e&\text{miss}&e\\\hline
 D,\ x_j&1&2,3&r+1,r-1&-2,-3&r+1,r-1\\
 D,\ y_j&0&3&r-1&-1,-2&r+1,r+1\\
 H,\ z&0&3&r&-1,-2&r+1,r
\end{array}
\]
There is at most one adjustable term per coordinate in any completion.
All displayed counts are positive, so every choice in the box gives
reports in $[0,2]^2$ and satisfies \eqref{eq:unb}.
\end{proof}

\begin{proposition}[Alphabet identity]\label{prop:count}
Let $n_s,n_t$ count distinct values on each axis, including zero if used.
Then
\begin{equation}\label{eq:two}
 \begin{aligned}
 D_0&=1+n_s+n_t-\ind\{\text{both axes use zero}\},\\
 J&=|\{(s_j,t_j):1\le j\le r\}|,\qquad K(v)=\max\{D_0,J\}.
 \end{aligned}
\end{equation}
One symbol is infeasible. Two symbols force $x_j=y_j=1$ for every $j$.
Three suffice if each axis is constant, for any $z$.
\end{proposition}

\begin{proof}
Record $D$ has $D_0$ vectors. In the full multiset $D+3$, both designated
units and one ordinary label $j$ have type 3, and $e=r-1$. The vector
$(1+x_j/(r-1),1+y_j/(r-1))$ takes exactly $J$ values. For completeness,
the other extensions of $D$ with adjustable terms obey
\[
\begin{array}{c|cccc}
T&D+2&D+(-1)&D+(-2)&D+(-3)\\\hline
\text{upper bound}&1+n_s&n_t&n_s+n_t&1+n_s .
\end{array}
\]
Indeed a miss of cost 2 can be either designated unit. A hit of cost 2
or a miss of cost 3 can instead belong to an ordinary label, which
adds at most one fixed vector. A miss of cost 1 identifies unit 0.
The adjustable extensions of $H$ have just one vector each, since both
designated types are then determined. All remaining records have at most
two literal vectors. The bounds are at most $D_0$. The conclusions follow
from $E$ and the intersection of the two axes in $D$.
\end{proof}

\subsection{An exact expression for the risk}
Let $\ActivePops$ contain the populations on which at least one $f_i$ has positive
design variance. Give these populations evaluation weights
$1\le w_P\le\kappa$, after a common rescaling. Keep \eqref{eq:unb} on
\emph{all} populations. Set
\begin{equation}\label{eq:risk}
 S(v)=M\sum_{P\in\ActivePops} w_P\sum_{i=0}^1\Var_P(v_i),\qquad
 S_K=\min_{K(v)\le K}S(v),\qquad R_K=\frac{S_K}{M\sum_P w_P}.
\end{equation}
By default, $w_P=0$ off $\ActivePops$. When averaging over the full product space we give the inactive populations positive weight too. This changes $R_K$ by a common factor and preserves all ratios. $S_\infty$ relaxes only the alphabet
limit. Minima exist for $K\ge2$ since the equality patterns define a finite
union of closed sets in a compact box.

Put
\[
 B=\frac{r+1}{r+2},\qquad p=1+\frac1{r+1},\qquad
 q=1+\frac1{r-1},\qquad d_z=1+\frac1r .
\]
For each ordinary label $j$, Table~\ref{tab:loss} lists eight populations.
All other ordinary units have type 4. The weights $a,b,m,n,\nu,\ell$ suppress the subscript $j$.
Each of $\nu$ and $\ell$ is the sum of two individual weights.

\begin{table}[ht]
\centering
\caption{Contributions to $S$ before multiplication by the indicated weights.
A grouped row gives the contribution of each population separately.}
\label{tab:loss}
\begin{tabular}{@{}lll@{}}
\toprule
Types of $0,1,j$ & Weight or sum & $M$ times the variance sum\\
\midrule
$(3,2,3)$ & $a$ & $B+p x_j^2$\\
$(3,3,3)$ & $b$ & $2B+q(x_j^2+y_j^2)$\\
$(3,-2,3)$ & $m$ & $B-2x_j+p x_j^2$\\
$(3,-3,3)$ & $n$ & $B-2x_j+q x_j^2$\\
$(-1,3,3),(-2,3,3)$ & $\nu$ & $B-2y_j+p y_j^2$\\
$(3,3,-3),(3,3,-4)$ & $\ell$ & $2B$\\
\bottomrule
\end{tabular}
\end{table}

The other eight populations have every ordinary unit of type 4. Order
the designated types as
\[
 (3,2),(3,3),(-1,3),(-2,3),(3,-2),(3,-3),(-1,2),(-2,2).
\]
Their respective contributions before weighting are
\[
 2B+d_z z^2,\quad 2B,\quad B,\quad B,\quad B,\quad B,\quad
 B-2z+pz^2,\quad B-2z+d_z z^2.
\]
To verify exhaustiveness, in an all-hit population a designated coordinate
varies exactly when its label can be omitted. With one miss, that miss
must be omissible for either coordinate to vary. Listing the completions
of $D,E,H$ with these properties gives precisely the $8r+8$ populations
above. Every adjustable completion is on the list. Outside it the outputs
have zero variance. Each varying literal coordinate has success probability
$1/M$ or $1-1/M$, so its scaled variance is $B$. If a reduction $x$
has full-record literal value $h$, the scaled change in second moment is
$(1+1/e)x^2-2(1-h)x$. The mean stays fixed. This proves the entries.

After optimizing the independent $z$ term, define
\begin{equation}\label{eq:ideal}
\begin{aligned}
 X_j&=p(a_j+m_j)+q(b_j+n_j),&s_j^*&=1-(m_j+n_j)/X_j,\\
 Y_j&=qb_j+p\nu_j,&t_j^*&=1-\nu_j/Y_j .
\end{aligned}
\end{equation}
Both ideals are interior. Completing squares gives
\begin{equation}\label{eq:quad}
 S(v)-S_\infty=\sum_{j=1}^r
 \bigl[X_j(s_j-s_j^*)^2+Y_j(t_j-t_j^*)^2\bigr].
\end{equation}
Table~\ref{tab:loss} gives $S_\infty>0$. Keep this constant when taking risk ratios.

\section{The sharp price of one bit}\label{sec:price}
With one bit the recipient can distinguish two reports for each $T$.
With two bits the limit is four, even if three would suffice.
For $K\ge3$, including $K=\infty$, write
$\Gamma_K=(S_2-S_K)/S_K$.

\begin{theorem}[Uniform bound over population sizes]\label{thm:sharp}
For every finite $r\ge2$, every $\kappa\ge1$ and every admissible weight
vector,
\begin{equation}\label{eq:L}
 \Gamma_K>L(\kappa)
 :=\frac{3+5\kappa}{3+17\kappa+24\kappa^2+8\kappa^3},
 \qquad 3\le K\le\infty.
\end{equation}
For each $\kappa$ the infimum over sizes and weights equals $L(\kappa)$.
One sequence attains this limit for all the indicated budgets.
\end{theorem}

\begin{proof}
It suffices to compare the best two-symbol table to a particular
three-symbol table. In the former $x_j=y_j=1$. Keep its optimal $z$.
Within each group of eight in Table~\ref{tab:loss}, suppress $j$ and put
\[
 P=a+b,\quad Q=b,\quad A=m+n,\quad C=\nu,\qquad
 E_x=\frac{a+m}{r+1}+\frac{b+n}{r-1},\quad
 E_y=\frac b{r-1}+\frac \nu{r+1}.
\]
Thus $X=P+A+E_x$ and $Y=Q+C+E_y$. The weighted contribution $T_j$ at
the forced values is
\[
 \begin{aligned}
 T_j&=(1+B)(P+Q)+(B-1)(A+C)+2B\ell+E_x+E_y\\
 &\le 2(P+Q)+4\kappa B+E_x+E_y .
 \end{aligned}
\]
Use the same two positive axis values in every group,
$d_0=1/(1+\kappa)$ and $d_1=1/(1+2\kappa)$, so that
$x_j=1-d_0$ and $y_j=1-d_1$. This is feasible with three symbols by
Proposition~\ref{prop:count}. Writing $h_i=2d_i-d_i^2$, the decrease is
\[
 G_j=h_0P+h_1Q-d_0^2 A-d_1^2 C+h_0E_x+h_1E_y.
\]
Define
\[
 g=\frac2{1+\kappa}+\frac1{1+2\kappa},\qquad
 \beta=\frac{g}{6+4\kappa}.
\]
The first four terms of $G_j$ equal $g$ at $P=2,Q=1,A=C=2\kappa$.
Since $P\ge2,Q\ge1,A,C\le2\kappa$ and
$h_0\ge h_1\ge 1/(1+\kappa)\ge2\beta$, those terms are at least
$g+2\beta(P+Q-3)=2\beta(P+Q)+4\kappa\beta$.
Also $h_0\ge3\kappa\beta$, as clearing positive denominators reduces the
claim to $6+19\kappa+16\kappa^2+\kappa^3\ge0$. Since $rE_x\ge4$,
\[
 \begin{aligned}
 G_j-\beta T_j
 &\ge4\kappa\beta(1-B)+(h_0-\beta)E_x+(h_1-\beta)E_y\\
 &\ge\frac{4\kappa\beta}{r+2}+\frac{8\kappa\beta}{r}.
 \end{aligned}
\]
The eight remaining populations contribute at most $10\kappa B$ to
$S_2$, by testing $z=0$, and their contribution is unchanged by the
comparison. Summing yields
\[
 (S_2-S_3)-\beta S_2\ \ge\
 \kappa\beta\left(\frac{4r}{r+2}+8-10B\right)
 =\kappa\beta\,\frac{2r+6}{r+2}>0 .
\]
As $0<S_\infty\le S_K\le S_3$, this proves \eqref{eq:L} by
$\beta/(1-\beta)=L(\kappa)$.

For sharpness take $a_j=b_j=1$ and every other individual weight equal to
$\kappa$. The ideals are constant on each axis, so $S_3=S_\infty$.
In the limit $p,q,B\to1$ the group contribution at the forced values
tends to $6+4\kappa$. The improvement obtained by choosing both ideals
tends to $4/(2+2\kappa)+1/(1+2\kappa)=g$ per group. The other eight
populations contribute $O(1)$ altogether. Thus $\Gamma_K$ tends to
$g/(6+4\kappa-g)$ as claimed.
\end{proof}

\paragraph{Absolute scale.}
Under equal weights put $A_x=2p+2q,\ A_y=2p+q,\ A_z=p+2d_z$.
Direct minimization gives
\begin{equation}\label{eq:uniform}
 \begin{aligned}
 S_3=S_\infty&=(11r+10)B-4r/A_x-4r/A_y-4/A_z,\\
 S_2-S_3&=r(A_x-2)^2/A_x+r(A_y-2)^2/A_y .
 \end{aligned}
\end{equation}
Consequently $S_\infty/r\to26/3$, $(S_2-S_3)/r\to4/3$ and the
relative increase tends to $2/13$. Averaged over the $8r+8$ active
populations, the absolute increase is asymptotic to $1/(6r)$. Averaging
over the full product space instead divides the scaled difference by
$M\cdot12\cdot5^r$. Appendix~\ref{sec:fixed} treats the separate question
of optimizing the weights at a \emph{fixed} size.

\section{Exact and approximate reporting on the same sequence}\label{sec:curve}
Let $K_\star$ be the least alphabet attaining $S_\infty$. Under equal
weights, \eqref{eq:uniform} and Theorem~\ref{thm:sharp} give $K_\star=3$.
Consider the weight perturbation
\begin{equation}\label{eq:seq}
 b_j=1+j/r^2,\qquad\text{all other individual weights equal to one}.
\end{equation}

\begin{theorem}[Three different costs]\label{thm:separate}
Along \eqref{eq:seq},
\[
 K_\star=2r+1,\qquad
 0\le \frac{S_3-S_\infty}{S_\infty}\le\frac1{4r(r+1)},\qquad
 \lim_{r\to\infty}\frac{S_2-S_4}{S_4}=\frac2{13}.
\]
In particular, the required fixed length for the exact optimum grows
without bound, whereas two bits suffice for vanishing relative error.
\end{theorem}

\begin{proof}
In \eqref{eq:ideal} the coefficients are
$X_j=2p+2q+qj/r^2$ and $Y_j=2p+q+qj/r^2$.
The ideals $1-2/X_j,1-2/Y_j$ are positive and strictly increasing on
each axis. By \eqref{eq:quad} they are unique. The $2r$ axis points and
one fixed point in $D$ give exactly $2r+1$ symbols, as $J\le r$.

For the second claim we give the general projection argument below.
Take $\kappa=1+1/r$ in \eqref{eq:kant}. Finally, for each budget
separately the perturbed optimum is between the equal-weight optimum
and $1+1/r$ times that optimum, by comparison on each table. The last
claim follows from \eqref{eq:uniform}.
\end{proof}

\paragraph{A classical efficiency bound.}
For any admissible weights,
\begin{equation}\label{eq:kant}
 \frac{S_3}{S_\infty}-1\le\frac{(\kappa-1)^2}{4\kappa}.
\end{equation}
Subtract the common target in each population from the equal-weight and
weighted unrestricted optima. Call the resulting vectors $u,v$. Use the
inner product that sums over coordinates and populations and averages
over sampling outcomes. The feasible centered reports form a convex set
before imposing a message limit. The first-order condition for $u$ gives
$\langle u,v\rangle\ge\|u\|^2$. Let $W$ multiply by $w_P$ on population
$P$. The equal-weight optimum uses three symbols. Cauchy--Schwarz gives
\[
 \frac{S_3}{S_\infty}
 \le \frac{\langle u,Wu\rangle}{\langle v,Wv\rangle}
 \le \frac{\langle u,Wu\rangle\langle u,W^{-1}u\rangle}{\|u\|^4}
 \le \frac{(1+\kappa)^2}{4\kappa}.
\]
The last step is Kantorovich's inequality~\cite[eq.~(1)]{newman}.
It follows by averaging $w+\kappa/w\le1+\kappa$ with squared-coordinate
weights and applying the arithmetic--geometric mean inequality.
The constant is familiar in the study of least-squares efficiency
\cite{bloomfield,knott}. The argument here uses a sum of variances and
a convex set of reports.

\subsection{Reducing the problem to two ordered lists}
Write $\rel_K$ for the optimum retaining only $D_0\le K$ in
\eqref{eq:two}, with all other statistical restrictions unchanged.

\begin{lemma}[Common ordering]\label{lem:order}
If some ordering of the ordinary labels makes each ideal coordinate
monotone, in either direction, $S_K=\rel_K$ for every $K\ge2$.
\end{lemma}
\begin{proof}
In a relaxed optimum, fix the centers used on each axis. Assign each
ideal to a nearest center on its axis, breaking ties consistently by
value. The loss cannot increase and the sets of used values can only
shrink. The two resulting lists form $n_s$ and $n_t$ intervals.
Their common refinement has at most $n_s+n_t-1$ intervals, so
$J\le n_s+n_t-1\le D_0$. This gives a feasible representative.
\end{proof}

The scalar problem for any given number of centers is weighted
one-dimensional least squares. If zero is used, the initial block in
increasing order is constrained to zero. Other blocks use their weighted
means. One may enumerate the use of zero on each axis and the division
of the budget, then use the standard interval recurrence
\cite{song,wang}. The statistical step is identifying when its output
is admissible for the joint problem.

\begin{proposition}[Risk at every budget]\label{thm:curve}
For the weights in \eqref{eq:seq}, define, for $A=X,Y$ and a nonempty
interval $I$ of indices, the mean $\bar A_I$ and the cost
\[
 C_A(I)=4\left(\sum_{j\in I}A_j^{-1}-|I|/\bar A_I\right).
\]
Let $F_A(a)$ be the minimum total cost over $a$ nonempty intervals
partitioning $1,\ldots,r$. For $K\ge3$,
\begin{equation}\label{eq:front}
 S_K-S_\infty=\min_{\substack{1\le a,b\le r\\a+b\le K-1}}
 \{F_X(a)+F_Y(b)\}.
\end{equation}
Risk decreases strictly from $K=2$ through $K=2r+1$. For fixed $K\ge3$,
with $a,b$ positive integers,
\begin{equation}\label{eq:limit}
 \lim_{r\to\infty}r^2\frac{S_K-S_\infty}{S_\infty}
 =\frac1{26}\min_{a+b=K-1}\left(\frac1{64a^2}+\frac1{27b^2}\right).
\end{equation}
If $K\to\infty$ and $K=o(r)$, the optimal allocation satisfies
$a/b\to3/4$ and the relative excess multiplied by $r^2(K-1)^2$
converges to $343/44928$.
\end{proposition}

\begin{proof}
A block has optimal report $1-2/\bar A_I$, so its loss is $C_A(I)$.
Equivalently
\[
 C_A(I)=4\sum_{j\in I}\frac{(A_j-\bar A_I)^2}{A_j\bar A_I^2}.
\]
Assigning even one axis value to zero costs at least
$(A_j-2)^2/A_j\ge1/3$. By the last identity, using one positive center
per axis costs at most
\[
 \frac{q^2(r^2-1)}{3r^3}(4^{-3}+3^{-3})<1/3 .
\]
Thus zero is excluded. Lemma~\ref{lem:order} gives \eqref{eq:front}.
Splitting any nonsingleton interval strictly reduces its cost since
the two subinterval means differ. The first strict decrease follows
from Theorem~\ref{thm:sharp}.

Write $c_X=4,c_Y=3$. Uniformly on all intervals,
$A_j=c_A+O(1/r)$ and $A_j-\bar A_I=q(j-\bar j_I)/r^2$.
The minimum sum of within-block squared index deviations for $a$
blocks, denoted $H_r(a)$, uses lengths differing by at most one, by
discrete convexity of $(n^3-n)/12$. If $r=ad+s$ with $0\le s<a$,
\[
 H_r(a)=\frac{(a-s)(d^3-d)+s((d+1)^3-d-1)}{12},\qquad
 F_A(a)=\frac{4q^2 H_r(a)}{r^4 c_A^3}\bigl(1+O(r^{-1})\bigr).
\]
The bound on the relative factor holds before taking the minimum and
the singleton case has zero cost. For $1\le a\le K=o(r)$ the first
identity gives $H_r(a)=r^3(1+O(K^2/r^2))/(12a^2)$ uniformly.
As $S_\infty/r\to26/3$, this proves \eqref{eq:limit}. For growing
budgets, the limiting objective for $a/(K-1)$ is strictly convex,
diverges at both endpoints, and has its unique minimum at $3/7$.
Rounding to the nearest integer changes the scaled objective by $o(1)$.
\end{proof}

For three and four symbols the constants in \eqref{eq:limit} are
$7/3456$ and $43/44928$. The fourth symbol reduces the leading
\emph{excess} by about $53\%$. Both reports still fit in two bits.

\section{When the pairing constraint changes the answer}\label{sec:pairs}
With $D_0\le K$ we have $n_s+n_t\le K-1$ unless both axes use zero.
In the latter case the sum can reach $K$. For example, both axes can
use $\{0,1/2\}$ at $K=4$. Thus \eqref{eq:two} gives
\[
 J\le\min\{r,n_s n_t\}\le\min\{r,\lfloor K^2/4\rfloor\}
 \quad\text{if }D_0\le K.
\]
This proves safety for $K\le4$ or $r\le K$. Outside this range it is easy
to draw a grid violating the count. To conclude that omitting $J$ can
bias an optimized risk, we must force \emph{every} relaxed optimum to
violate the count with weights attainable in the sampling design.

\begin{theorem}[Exact range for dropping the pair count]\label{thm:grid}
Fix integers $r,K\ge2$. Allow arbitrary positive evaluation weights.
Then $S_K=\rel_K$ for every weight vector if and only if
\[
 K\le4\qquad\text{or}\qquad r\le K.
\]
For $K\ge7$ and $r\ge K+1$, a strict gap is possible under every prescribed
weight-ratio bound $\kappa>1$.
\end{theorem}

\begin{proof}
Only the strict examples remain. Use one ordinary label per selected
grid cell $(i,j)$. Choose its five coefficients by
\begin{equation}\label{eq:grid}
 (a,b,m,n,\nu/2)=c_{ij}(1,1,u_i,u_i,w_j).
\end{equation}
Split the two weights making up $\nu$ equally. Unspecified individual
weights are one. The ideals are
\[
 s_i^*=1-\frac{2u_i}{(p+q)(1+u_i)},\qquad
 t_j^*=1-\frac{2w_j}{q+2pw_j}.
\]
For $K\ge7$, use two rows and $K-3$ columns. Select the entire first
row and the first four cells of the other. Repeat selected cells if
needed. Take $c_{ij}=1$ and distinct values within each list $u,w$
in $[1,\kappa]$. The unique ideal assignment has positive coordinates,
$D_0=K$ and $J=K+1$. Hence $\rel_K=S_\infty<S_K$ by compactness.

For the remaining budgets the following construction works for all
$K\ge5$. Put $d=K-3$. Use the $K+1$ cells
\[
 (0,0),\ (1,0),\ (0,1),\ (0,2),\quad (1,j)\quad(1\le j\le d).
\]
Fill any remaining labels with copies of $(1,1)$. Choose
$u_0=w_0=8,\ u_1=1/2,\ w_j=1/(j+2)$ for $j\ge1$. Let $c_{00}=1$,
$c_{ij}=1/10$ when exactly one index vanishes and
$c_{ij}=N=1000(d+4)^4$ otherwise. These positive weights can be
rescaled together. We compare losses before rescaling.

Send the lowest ideal on each axis to zero and keep the other levels.
The assignment is strictly nearest since $r\ge6$ implies
\[
 s_0^*<1/4,\quad t_0^*<1/5,\quad s_1^*>2/3,\quad
 t_j^*>3/5\quad(j\ge1).
\]
The total weights of the two low levels are
$(6/5)9(p+q)$ and $(11/10)(q+16p)$. Thus this assignment costs
$Z<(6/5)22/16+(11/10)20/25=2.53$ above $S_\infty$.

Merging distinct levels $x,y$ of total masses $A,C$ costs at least
\begin{equation}\label{eq:merge}
 \frac{AC}{A+C}(x-y)^2,
\end{equation}
by minimizing over their common center \cite{ward}. Each low mass exceeds 17
and each high mass is at least $N$. A low--high merge therefore costs
more than $16(2/5)^2=2.56$. Consecutive high vertical levels differ by
at least $1/[2(d+4)^2]$, by subtracting the fractions
$1-2/[q(j+2)+2p]$. Merging two high levels costs at least
$N/[8(d+4)^4]=125$.

Reassign any relaxed competitor of cost at most $Z$ to nearest centers,
resolving ties equally for equal ideals. It cannot merge any two levels.
The axes need at least $2$ and $K-2$ centers. Hence $D_0\le K$ forces
exactly these counts and a zero on both axes. By order, the lowest levels
use zero. This uses all $Z$, forcing every other center to its ideal.
No extra center was available before reassignment, and nearest assignments
are now strict. Every relaxed optimum therefore uses $K+1$ distinct pairs.
The full minimum is attained and is strictly larger.
\end{proof}

\subsection{Computing the gap when one pair must be shared}
Call labels of the same type for this calculation if their complete
two-variable loss functions in \eqref{eq:quad} are positive multiples of
one another. A type here refers to a loss, distinct from a sampled
signed cost.

\begin{lemma}[Reduction by equality of pairs]\label{lem:force}
Repeated copies of a loss type can be combined, summing their weights,
in both optimization problems. After combination, if there are $m=K+1$
types, the full optimum is the least of the $\binom m2$ relaxed optima
obtained by forcing a specified pair of types to report the same vector.
\end{lemma}
\begin{proof}
For each type choose the best \emph{whole pair} among those it already
uses. Assign this pair to all copies. Neither the loss nor either count
increases. Conversely any combined assignment expands to the original
labels. When $m=K+1$ at least two types agree in every feasible full
solution, and forcing agreement of any two guarantees $J\le K$.
For a forced group replace each ideal coordinate by its weighted mean
on that axis and keep the within-group sum of squares. For two types
this constant is \eqref{eq:merge} on each axis. Now each group is a
single observation, so solving the relaxed scalar problems preserves
the required equalities.
\end{proof}

More generally, for $m>K$ minimize over partitions into exactly $K$
nonempty groups with equality imposed inside each group. Every feasible
partition with fewer groups admits such a refinement, since different
groups may still use equal outputs. This gives a finite exact method.
The number of partitions can be large.

\paragraph{Eight units.}
At $r=6,K=5$, use all six cells of a $2$ by $3$ grid in
\eqref{eq:grid}, with $u=(8,1/2)$, $w=(8,1/2,1/8)$ and $c_{ij}=128$
if $ij>0$, one otherwise. Then
\begin{equation}\label{eq:example}
 \rel_5=\frac{249879908539}{261468480},\qquad
 S_5-\rel_5=\frac{3584007}{36261056}.
\end{equation}
The resulting relative difference is only about $0.01034\%$. This is
a strict counterexample to equality at the smallest possible size.
Appendix~\ref{sec:hand} proves the value without a search over partitions.
Appendix~\ref{sec:threshold} addresses which weight ranges can give a
gap across sizes. Comparing five and six symbols does not save a bit.
Both alphabets use three bits.

\section{Discussion}\label{sec:discussion}
The sharp price comes from the output forced by the two-symbol budget on
a single anonymous record. The loss from ignoring pairs has a different
source. Compensation, required by unbiasedness, can reveal which of several
scalar outputs were paired. More symbols allow a richer set of such pairs
even as both optimal risks decrease.

These statements concern a specified family of heterogeneous supports.
Changing the admissible types, allowing several omissions, giving the
decoder less side information, or permitting stochastic encoders changes
the feasible set. The exact-alphabet result also assumes reproduction of
real outputs without tolerance.

\appendix
\section{Choosing weights at a fixed size}\label{sec:fixed}
The uniform bound in Theorem~\ref{thm:sharp} is approached as size grows.
Its fixed-size counterpart admits a different calculation.

\begin{proposition}\label{prop:fixed}
For fixed $r$ and $\kappa$, $\min_w\Gamma_K(w)$ is the same for every
$K\ge3$, including infinity. At $r=\kappa=2$ the minimum is
\[
 \frac{119795+65\sqrt{154857}}{525696}\simeq0.276536 .
\]
No assignment using only the endpoints of the weight interval attains it.
\end{proposition}
\begin{proof}
Average $w$ over permutations of the ordinary labels to obtain $\bar w$.
For each budget separately $S_K$ is the infimum of linear functions of
the weights, hence concave. Invariance gives $S_K(\bar w)\ge S_K(w)$.
In the two-symbol case the axes are forced and the only optimization is
over $z$ on eight populations left fixed by the permutations. Thus
$S_2(\bar w)=S_2(w)$ and $\Gamma_K(\bar w)\le\Gamma_K(w)$. At symmetric
weights the ideals are constant on each axis and $S_3=S_\infty$.
The minima exist by continuity on the weight box.

The last row in Table~\ref{tab:loss} and the eight remaining populations
contribute equally under the two budgets being compared. Raising their
weights to $\kappa$ increases that common contribution weakly, even after
minimizing over $z$. Write $a,b,m,n\in[1,\kappa]$, $\nu\in[2,2\kappa]$
for the remaining common group weights. Using \eqref{eq:ideal}, set
\[
 \begin{aligned}
 U=S_2/r
 &=B(a+2b+m+n+\nu+4\kappa)+X+Y-2(m+n+\nu)\\
 &\quad+\frac{\kappa}{r}\left(10B-\frac4{2d_z+p}\right),\\
 G=(S_2-S_\infty)/r
 &=\frac{(X-m-n)^2}{X}+\frac{(Y-\nu)^2}{Y}.
 \end{aligned}
\]
Here $U$ is positive affine and $G$ is convex by the quadratic-over-linear
inequality. Minimize $F=G/U$, then recover $\Gamma_K=F/(1-F)$.
For $r=\kappa=2$ try $(a,b,m,n)=(1,1,2,1)$. On this line
\[
 U=\frac{13\nu+3288}{156},\qquad
 G=\frac{4\nu^2+198\nu+369}{24(2\nu+3)}.
\]
The derivative of $F$ has the sign of $2368\nu^2+6636\nu-54207$.
Take $\nu_*=(15\sqrt{154857}-1659)/1184\in(7/2,4)$ and
$\lambda=F(\nu_*)\in(0,1/4)$. At this point $G-\lambda U=0$ and its
derivatives in the five coordinates are
\[
 \begin{array}{c|ccccc}
 &a&b&m&n&\nu\\ \hline
 &\frac{55}{48}-\frac{25}{12}\lambda
 &\ge\frac{55}{32}-\frac{11}{2}\lambda
 &-\frac5{48}-\frac{\lambda}{12}
 &\frac{15}{32}-\frac{3\lambda}{4}&0 .
 \end{array}
\]
The strict signs on the four faces and convexity prove global optimality
and force these four faces at every minimum. The one-dimensional
minimizer is unique. Substitution gives the stated value. Averaging any
endpoint assignment would yield a half-integer $\nu$, contradicting
the irrationality of $\nu_*$.
\end{proof}

\newpage
\subsection{A single population with twice the weight}
For $r=2$ give the single population $(3,3,3,4)$ twice the weight of
each other population, so $\sum_P w_P=301$. Then $S$ is
\[
 51/2+\sum_{i=1}^4(A_i d_i^2-4d_i)+13z^2/3-4z ,
 \quad A=(26,20,20,14)/3,\quad d=(x_1,x_2,y_1,y_2).
\]
The optimum has $z=6/13$. On each axis enumerate five cases for its two
reductions. Both can equal one, exactly one can be fixed at one in either
order, they can share a free value, or they can be free separately. Every
free block $G$ uses $2|G|/\sum_{i\in G} A_i$. Testing the 25 combinations
by \eqref{eq:two} gives
\[
\begin{array}{c|cc|c}
K &(x_1,x_2)&(y_1,y_2)&R_K\\\hline
2 &(1,1)&(1,1)&2749/93912\\
3 &(6/23,6/23)&(6/17,6/17)&32127/1748552\\
4 &(6/23,6/23)&(3/10,3/7)&462057/25199720\\
5\text{ or more}&(3/13,3/10)&(3/10,3/7)&20073/1095640
\end{array}
\]
Thus the three-, four- and five-symbol risks can all be different for
one fixed choice of weights.

\section{A direct check of the eight-unit example}\label{sec:hand}
List the labels in the order $00,01,02,10,11,12$. The two coordinates
of their squared losses in \eqref{eq:quad} have the following levels.
The last column gives individual masses multiplied by 35.
\[
\begin{array}{ccll}
\text{axis}&\text{level}&\text{ideal}&35\text{ times masses}\\ \hline
s&0&89/369&738,\ 738,\ 738\\
s&1&88/123&123,\ 15744,\ 15744\\
t&0&61/341&682,\ 682\\
t&1&47/82&82,\ 10496\\
t&2&173/208&52,\ 6656
\end{array}
\]
Setting both lowest levels to zero and keeping the others costs
$Z=7232854/1468005$. Consider any table costing at most $Z+\delta$
above $S_\infty$, with $\delta=1/10$. We will exhibit a full competitor
within this range.

\paragraph{The available centers.}
Holding those centers fixed, do a nearest reassignment for the relaxed
problem with consistent ties. The least cost for merging two entire
levels on an axis is $64000125/11925793>Z+\delta$, by \eqref{eq:merge}.
Thus two horizontal and three vertical centers are necessary. Both axes
use zero and there is no room for a spare center. By ordering, both
lowest levels go to zero, proving the relaxed minimum $Z$.
For the other levels the masses are $31611/35,10578/35,6708/35$.
Any displacement to a boundary of the following intervals would cost
at least $398223/2600000>\delta$ in addition to $Z$. The intervals are
\[
 I_x=[.70,.73],\qquad I_1=[.55,.60],\qquad I_2=[.80,.86].
\]
The finite decimals here and below denote exact rational numbers.

\paragraph{Returning to the original assignment.}
The nearest assignment uses six distinct pairs. To have at most five, at
least one coordinate must use a different center. For a label with ideal
$u$, mass $w$, nearest interval $I$, and alternative interval $I'$,
use $[0,0]$ for zero. At fixed centers the extra loss is at least
\begin{equation}\label{eq:dev}
 w\left(\operatorname{dist}(u,I')^2-\max_{x\in I}(x-u)^2\right).
\end{equation}
Using the actual masses, we obtain the minimum bound over alternative
centers per label, rounded down to $0.001$.
\begin{center}
\begin{tabular}{@{}lrrrrrr@{}}
\toprule
 &00&01&02&10&11&12\\\midrule
$s$ & 3.212 & 3.212 & 3.212 & 1.798 & 230.144 & 230.144 \\
$t$ & 2.060 & 0.118 & 0.078 & 2.060 & 15.213 & 10.020 \\
\bottomrule
\end{tabular}
\end{center}
Among six horizontal and twelve vertical changes only moving label $02$
from vertical level 2 to level 1 can cost at most $\delta$. Its bound
is $137/1750$. The least other bound is $104/875>\delta$. Simultaneous
deviations cannot cancel, since all are measured at the same centers.

\paragraph{Optimizing the surviving assignment.}
Pool vertical weights $A=10578/35$ and $C=52/35$. The new center is
$(A(47/82)+C(173/208))/(A+C)=4885/8504$. The additional cost is
\[
 \frac{AC}{A+C}(47/82-173/208)^2=\frac{3584007}{36261056}<\delta.
\]
The middle vertical group now contains $01,02,11$. All three vertical
reports change. Only $12$ retains the upper vertical ideal. The positive
horizontal center stays fixed. Adding $S_\infty=2421992976893/2547450048$,
with $z=42/73$, gives \eqref{eq:example}.

The table below shows what the extra constraint changes. Write
$x=88/123$, $y=47/82$, $z'=173/208$ and $y'=4885/8504$.

\begin{center}
\begin{tabular}{@{}lcccccc@{}}
\toprule
Label &00&01&02&10&11&12\\\midrule
Horizontal, both & $0$&$0$&$0$&$x$&$x$&$x$\\
Vertical, relaxed & $0$&$y$&$z'$&$0$&$y$&$z'$\\
Vertical, full & $0$&$y'$&$y'$&$0$&$y'$&$z'$\\
\bottomrule
\end{tabular}
\end{center}
Only labels $01$ and $02$ share a complete output pair in the full
solution. The horizontal assignment is unchanged.

\paragraph{Repeating the six types.}
Give each cell $n$ copies, with $r=6n$, and divide $S$ by $n$.
Lemma~\ref{lem:force} fixes both feasible sets in six-type coordinates.
Their quadratic objectives converge uniformly on the box as $p,q,B$
tend to one, so their minima converge. The limiting horizontal ideals
are $1/9,2/3$ with masses $(18,18,18,3,384,384)$ and the vertical ones
are $1/17,1/2,4/5$ with masses $(17,2,5/4,17,256,160)$.
The preceding argument with $\delta=9/80$ and intervals
$[.64,.69],[.47,.53],[.77,.83]$ gives
\[
 Z=40/51,\qquad
 \min\text{ merge cost}=29025/4964,\qquad
 \min\text{ boundary cost}=1161/8000.
\]
All deviations except the same one cost at least $18/125$ by
\eqref{eq:dev}. The new vertical center is $520/1037$, and the exact
extra loss is $1161/10370<9/80$. Table~\ref{tab:loss} gives
$S_\infty/n\to547153/510$, since the eight tail contributions vanish
after division. In particular
\[
 \lim_{n\to\infty}\frac{S_5-\rel_5}{\rel_5}
 =\frac{1161/10370}{547153/510+40/51}
 =\frac{3483}{33400733}.
\]
The ratio between the largest and smallest evaluation weights here is
1024. The size of this effect need not persist near a threshold.

\clearpage
\section{Weight thresholds for five and six symbols}\label{sec:threshold}
This appendix concerns $S_K-\rel_K$ at a fixed alphabet size. Define
\[
 \psi(x)=x(x-2),\qquad U(k)=\frac{k(1+2k)}{k+2},\qquad
 B_*(k)=\frac{2k^2}{k+4},\qquad
 V(k)=\frac{k+B_*(k)}{k+B_*(k)+2}.
\]
Let $k_5,k_6$ be the roots in the indicated intervals.
\begin{center}
\begin{tabular}{@{}clll@{}}
\toprule
$K$& Equation & Interval & Approximate root\\\midrule
5&$\psi((1+k)V(k))\psi(U(k))=1$ &$(2.27,2.28)$&$2.27124445$\\
6&$\psi(k)\psi(U(k))=1$ &$(2.19,2.20)$&$2.19620549$\\
\bottomrule
\end{tabular}
\end{center}
At each interval's endpoints direct substitution gives a product below
and above one, respectively. The two arguments of $\psi$ exceed two
and increase there. This establishes existence and uniqueness within
each interval. For $K=6$, subtracting one from the product gives
$(k-1)^2(4k^4-13k^2-12k-4)/(k+2)^2$.

\begin{theorem}[A guarantee across sizes]\label{thm:threshold}
Fix $K=5$ or $6$. If $1\le\kappa\le k_K$, then $S_K=\rel_K$ at every
size for all admissible weights. If $\kappa>k_K$, there are $K+1$ fixed
types of ordinary-label weights with positive limiting frequencies and
a constant $\eta>0$ such that for every sufficiently large integer $r$
their rounded frequencies give
\[
 \frac{S_K-\rel_K}{\rel_K}\ge\eta .
\]
The constant may depend on the design and on $\kappa$.
\end{theorem}

\subsection{A necessary condition for a gap}
Normalize weights to $[1,k]$, where $k=\kappa$. Suppose a gap exists.
Then $r>K$. Reassign a relaxed optimum to nearest centers, consistently
breaking ties and discarding unused centers. Each remaining positive
center is a weighted mean of its assigned ideals. If zero is not used
on both axes, $J\le\lfloor(K-1)^2/4\rfloor\le K$. If either axis uses
only one value, $J\le K$ as well. A gap therefore requires a shared
zero and at least one positive center on each axis.

Write $h,g$ for the smallest positive centers. Denote the weighted means
of the ideals currently assigned to zero by $l_x,l_y$, with total masses
$W_x,W_y$. Let
\[
 P=W_xl_x^2,\qquad Q=W_yl_y^2,\qquad \rho_x=h/l_x,\qquad \rho_y=g/l_y .
\]
Replace the horizontal zero by $l_x$ and send the vertical zero group
to $g$. The axis count remains feasible and no zero is needed, hence
$J\le K$. This changes the cost by $-P+Q\psi(\rho_y)$. Reversing the
axes gives $-Q+P\psi(\rho_x)$. Both changes must be strictly positive,
which implies
\begin{equation}\label{eq:needed}
 \rho_x>2,\qquad \rho_y>2,\qquad \psi(\rho_x)\psi(\rho_y)>1.
\end{equation}

\subsection{Restrictions imposed by the original weights}
For this direction take $k\le2.28$ and $r\ge6$. Let $\bar d=(p+q)/2$.
In \eqref{eq:ideal}, $s^*$ increases with $a,b$ and decreases with $m,n$.
For the $n$ derivative use $p+q-(q-p)k>0$. Thus
\[
 L_r=1-\frac{k}{\bar d(1+k)}\ \le s^*\le\
 H_r=1-\frac{1}{\bar d(1+k)},\qquad \rho_x\le H_r/L_r\le k.
\]
Write $t^*(z')=(z'+A)/(z'+C)$ for $z'=b/\nu$, with
$A=(p-1)/q\ge0$ and $C=p/q\le1$. For $z_2\ge z_1>0$,
\[
 \frac{t^*(z_2)}{t^*(z_1)}=
 \frac{z_2+A}{z_1+A}\frac{z_1+C}{z_2+C}
 \le\frac{z_2}{z_1}\frac{z_1+1}{z_2+1}.
\]
Putting $z_2=k/2$ and $z_1=1/(2k)$ gives $\rho_y\le U(k)$.
Equation~\eqref{eq:needed} already excludes $k\le k_6$ for six symbols,
including equality. If either upper bound is at most two, the strict
conditions fail immediately.

For five symbols $n_s+n_t\le5$ and $n_sn_t>5$ require a full $2$ by $3$
or $3$ by $2$ grid. The same $b$ controls both coordinates at each cell.

\paragraph{Two horizontal values.}
A label sent to horizontal zero and the largest vertical center has
$s^*\le H_r/2$ and $t^*>g$ by nearest assignment. Holding its $b$ fixed,
\[
 s^*\ge1-\frac{2k}{p(1+k)+q(b+k)}
       \ge1-\frac{2k}{\bar d(1+b+2k)} .
\]
Consequently $b\le D(k)=2k^2/(k+2)-1$ by $\bar d\ge1$.
If $D(k)<1$ the label cannot exist. Otherwise the vertical ratio bound
gives $\rho_y\le D(k)(1+2k)/(D(k)+2)$. Both upper bounds increase.
Even at $k=2.28$ their product after applying $\psi$ is
$15424357486041/32868722265625<1$, ruling out two horizontal and three vertical values.

\paragraph{Three horizontal values.}
A label sent to vertical zero and the largest horizontal center satisfies
$s^*>h$ and $t^*\le g/2$. The maximum vertical ideal divided by this
label's ideal is at least two. By the ratio bound this requires
\[
 \frac{k}{k+2}\bigg/\frac b{b+2k}\ge2,\qquad b\le B_*(k).
\]
Here $s^*\le1-2/[p(k+1)+q(b+1)]\le1-2/[\bar d(k+b+2)]$.
The ratio of this last expression to $L_r$ is largest at $\bar d=1$,
so $\rho_x\le(1+k)V(k)$. Equation~\eqref{eq:needed} excludes $k\le k_5$.
This proves the first assertion of Theorem~\ref{thm:threshold}.

\subsection{A construction with positive limiting frequencies}
Take $k_K<k<\kappa$ sufficiently close to $k_K$. First work in a
limiting objective with $p=q=B=1$. Write
\[
 L=\frac1{1+k},\qquad M_0=\frac{k+1}{k+3},\qquad
 l=\frac1{1+2k},\qquad H_0=\frac{k}{k+1},\qquad G_0=\frac{k}{k+2}.
\]
For five symbols take $h_1<h_2<V(k)$ close to $V(k)$ and $g_1=G_0$.
For six take $h_1<h_2\le H_0$ close to $H_0$ and
$g_1<g_2\le G_0$ close to $G_0$. Choose $0.1<c<0.6$ so that
\begin{equation}\label{eq:freq}
 P_0\psi(h_1/L)>Q_0,\qquad Q_0\psi(g_1/l)>P_0,\qquad
 P_0=2L,\quad Q_0=(1+c)l .
\end{equation}
Indeed the product of the two $\psi$ factors is strictly above one
before separating the centers and remains so for small separations.
At the root the bounds on $c$ meet at $2L/(l\psi(U(k_K)))-1$,
with $L,l$ evaluated there. Substituting the two bracketing intervals
bounds this expression strictly between $0.1$ and $0.6$. Continuity
gives the required choices. We fix all centers before varying frequencies.

In Table~\ref{tab:freq} the row $F$ is present only for five symbols.
In that case choose $1<b'<B_*(k)$ sufficiently near $B_*(k)$ so that
its horizontal ideal exceeds $h_2$ and its vertical ideal is below
$G_0/2$. Such a choice follows from the defining identity for $V$ and
$B_*/(B_*+2k)=G_0/2$.

Use all pairs of anchor centers in the last row. As the centers approach
their stated limits, $2h_i/(1-h_i)-k$ approaches $B_*(k)$ for $K=5$
and $k$ from below for $K=6$. The quantity $k(1-g_j)/(2g_j)$ tends to
one from above or equals one. Thus the coefficients lie in $[1,k]$ for
the indicated choices. Split $\nu$ equally between its two populations.

\begin{table}[ht]
\centering\small
\caption{Ordinary-label weights, limiting ideals and relative masses.
All unlisted evaluation weights equal one.}\label{tab:freq}
\begin{tabular}{@{}clcc@{}}
\toprule
Type & $(a,b,m,n,\nu/2)$ & $(s^*,t^*)$ & Mass\\\midrule
$A$ & $(1,1,k,k,k)$ & $(L,l)$ & $\eps$\\
$B'$ & $(k,1,1,1,k)$ & $(M_0,l)$ & $c\eps$\\
$E$ & $(1,1,k,k,1)$ & $(L,1/3)$ & $\eps^2$\\
$F$ & $(k,b',1,1,k)$ & $\bigl(\frac{k+b'}{k+b'+2},\frac{b'}{b'+2k}\bigr)$ & $\eps^2$\\
Anchor & $\bigl(\frac{2h_i}{1-h_i}-k,k,1,1,\frac{k(1-g_j)}{2g_j}\bigr)$
 & $(h_i,g_j)$ & $1$\\
\bottomrule
\end{tabular}
\end{table}

Consider the excess in \eqref{eq:quad} with these unnormalized masses.
The anchor coordinates together with a shared zero give a competitor of
cost at most
\begin{equation}\label{eq:competitor}
 \eps(P_0+Q_0+C_0)+O(\eps^2),\qquad C_0=c(k+3)(h_1-M_0)^2.
\end{equation}
Here $A$ uses $(0,0)$, and $B'$ uses $(h_1,0)$.
Suppose along some sequence $\eps\downarrow0$ a relaxed optimizer
does not use a shared zero. Each anchor has mass one, so each distinct
anchor coordinate has an available center within $O(\sqrt\eps)$.
The $K-2$ within-axis distinct coordinates plus the fixed vector
$(1,1)$ leave at most one extra scalar center. Pass to a subsequence
fixing its axis and its limiting location. A missing extra center
can be treated as an unused one.

Divide by $\eps$ and retain only the contributions of $A,B'$. With the
extra center on the vertical axis, their horizontal limiting cost is at
least $P_0(h_1/L-1)^2+C_0$. With the extra center on the horizontal
axis, their vertical contribution is at least $Q_0(g_1/l-1)^2$ and
their horizontal contribution is at least $C_0$. To see the latter
write $u=2(1+k)$ and $v'=c(k+3)$. If $A$ takes an anchor, it costs
at least $u(h_1-L)^2>C_0$. If both take the extra center, their cost
is at least $uv'(M_0-L)^2/(u+v')>C_0$. If only $A$ takes it, $B'$
pays at least $C_0$. The strict comparisons follow from $u>6$,
$0<v'<3.18$, $L<.32$, $.61<M_0<.63$ and $.65<h_1<.70$.

In either case \eqref{eq:freq} makes the limiting lower bound strictly
larger than the coefficient in \eqref{eq:competitor}, a contradiction.
Thus every relaxed optimum uses a shared zero for sufficiently small
$\eps$. No other centers remain available besides the anchor centers,
which converge to their indicated values. The choices below are strict in the limit.
Indeed $2L<h_1$, $2l<g_1$, $h_1/2<M_0<h_1$ and
$g_1/2<1/3<g_1$. In row $F$ the horizontal ideal exceeds $h_2$
and the vertical ideal is below $g_1/2$. Thus the additional pairs are $(0,0)$ for $A$, $(h_1,0)$
for $B'$, $(0,g_1)$ for $E$ and, for five symbols, $(h_2,0)$ for $F$.
Together with the anchor pairs these give $K+1$ pairs. Hence there is no
jointly feasible relaxed optimizer. Compactness gives a strict gap.

\paragraph{Returning to integer sizes.}
Fix one sufficiently small \emph{positive} $\eps$ now. Normalize the
masses to positive proportions $\lambda_i$. Give each type
$\lfloor r\lambda_i\rfloor$ copies and distribute the remaining labels
one each in a fixed order. By Lemma~\ref{lem:force} the two problems can
both be posed on the fixed box of type coordinates once every type occurs.
Their feasible sets are compact and fixed. For $S/r$, coefficients
converge as the proportions converge, $p,q,B\to1$, and the eight remaining
populations contribute $o(1)$. This gives uniform convergence on each
feasible set and convergence of both minima. The limiting denominator
is positive by the two fixed-variance rows per label. Half the limiting
relative gap serves as $\eta$. This proves the second assertion for
all sufficiently large integers $r$. \hfill$\square$

\clearpage
\section{Reproduction and scope of the checks}\label{sec:repro}
Run \texttt{python -B -O reproduction/verify.py} with Python 3.10 or
later. The scripts use standard-library rational arithmetic.

\paragraph{Sampling.}
\texttt{check\_design.py} draws every ordered sample under the stated
stopping rule, then consolidates identical records. It uses the observed
multiplicities to compute the compensation on each full record. It checks
the output range, consistency across populations that produce the same
record, unbiasedness in each coordinate, alphabet size and risk. The
equal-weight checks average over the complete product space.
\begin{center}
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$r$ & Populations & Permutations in total & $|\ActivePops|$ & $R_2$ & $R_3$\\
\midrule
2 & 300 & 7,200 & 24 & $29/1170$ & $1529/91000$\\
3 & 1,500 & 180,000 & 32 & $17803/3525000$ & $72889/19387500$\\
\bottomrule
\end{tabular}
\end{center}
Four further axis assignments per size test ties and zeros. For the
single doubled weight in Appendix~\ref{sec:fixed}, all 25 candidate
groupings are evaluated against the same draw counts.

\paragraph{Independent reconstruction.}
\texttt{check\_reduction.py} starts with the reachable records. It uses
miss completions and completions with no full sample to find which
proper coordinates can change. It eliminates each full report by the
mean constraint and compares every coefficient of the resulting variance
polynomial, including mixed terms, to Section~\ref{sec:model}.
For $r=2,3$ it uses every permutation. For $r=6$ it groups permutations
by their last label, giving $1{,}500{,}000$ equally weighted cases across
all populations.
\begin{center}
\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$r$ & Populations & Cost $\le\tau$ & Full certain & Full possible &
Free coordinates & $|\ActivePops|$\\\midrule
2 & 300 & 50 & 180 & 292 & 5 & 24\\
3 & 1,500 & 528 & 1,188 & 1,484 & 7 & 32\\
6 & 187,500 & 150,924 & 183,276 & 187,372 & 13 & 56\\
\bottomrule
\end{tabular}
\end{center}
The three count columns are nested. The total cost can exceed the quota
even when every permutation samples all units. For instance, at $r=2$
the costs $(3,2,3,3)$ sum to 11, yet deleting any one item leaves at most 9.
The same script tests one representative of each equality pattern with
a distinguished zero on both axes at $r=2,3$, taking $z=0,1$ in turn
(50 and 450 checks). It reconstructs the unrestricted baseline for
Appendix~\ref{sec:hand} directly from the polynomials.

\paragraph{Pair constraints.}
\texttt{short\_proof.py} evaluates all 18 deviation bounds in
Appendix~\ref{sec:hand} at the finite size and in the replication limit.
\texttt{pair\_certificate.py} solves the forced-pair problems twice, once
by interval partitions and once by unrestricted set partitions on each
axis. It checks seven cases, including the small grid, its replication
limit and designs above both thresholds. It also brackets the roots by
rational sign tests. The finite checks support the examples. The proofs
of the bounds uniform in size and the limiting assertions are analytic.

\paragraph{Two designs just above threshold.}
In Table~\ref{tab:freq} take $\eps=10^{-7}$, multiply the masses by
$10^{14}$ and use these integers as multiplicities. For $K=5$ use
$(k,c)=(2.28,.21)$, $h_1=V-1/2000$, $h_2=V-1/4000$ and
$b'=B_*-1/2000$. For $K=6$ use $(k,c)=(2.20,.46)$ with
$(h_1,h_2)=(H_0-1/2000,H_0)$ and $(g_1,g_2)=(G_0-1/2000,G_0)$.
The relative gaps are strict but very small.
\begin{center}\small
\begin{tabular}{@{}rrcc@{}}
\toprule
$K$ & $r$ & Least-cost shared pair & $(S_K-\rel_K)/\rel_K$\\\midrule
5 & $200000012100002$ & $B',F$ & $4.082\times10^{-22}$\\
6 & $400000014600001$ & $A,E$ & $4.322\times10^{-17}$\\
\bottomrule
\end{tabular}
\end{center}

\paragraph{Use of AI.}
ChatGPT and Codex contributed substantially to the mathematical
exploration, derivations, implementation, checks and writing of this
draft. DeepSeek assisted with alternative derivations and checks.
Gemini assisted with literature searches and critical reading.
The included programs check finite instances. The general proofs remain
open to scrutiny. This draft has not undergone external peer review.
\end{document}